\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Degree, Homology and the Randomized Query Complexity of Monotone Functions}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{R}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\OR}{\mathrm{OR}}
\newcommand{\AND}{\mathrm{AND}}

\newcommand{\bits}{\{0,1\}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}

\newcommand{\ind}[1]{\mathbf{1}\!\left[#1\right]}

\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\Tr}{\mathop{\mathrm{Tr}}\nolimits}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\HH}{\widetilde H}
\newcommand{\W}{\mathcal W}

\title{Degree, Homology and the Randomized Query Complexity\\of Monotone Functions}
\author{Sebastian Ben Daniel\\[2pt]
\small Ben-Gurion University of the Negev\\
\small\texttt{sebastia@post.bgu.ac.il}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that every monotone Boolean function of real degree $d$ has
bounded-error randomized query complexity $R=\Omega(d^{2/3})$. For arbitrary Boolean functions
the best bound in terms of degree is $\Omega(d^{0.5148})$, due to
Kothari, and the balanced AND--OR tree shows that the exponent for
monotone functions is at most $0.7537$. We also prove that if the
complex of zero sets that preserve a win has nonzero reduced homology in
dimension $s-2$, then $R=\Omega(d/(s\log 2s)^{1/3})$, so low-dimensional
homology forces nearly linear cost; this is a randomized counterpart of
the topological method of Kahn, Saks and Sturtevant.

The degree and homology bounds follow the influence argument of
O'Donnell, Saks, Schramm and Servedio, which uses a transitive symmetry group to make all influences
equal. We remove the symmetry by producing a product measure under which
the function is balanced and its covariances with the coordinates are
equal: for degree by a Brouwer degree computation, and for homology by
Morse theory on a family of product measures, using an entropy bound on
the Hessian at critical points.

Neither bound needs symmetry, so both apply to monotone extensions of a
function from the cube to a grid. Every such extension of $f$ has a unit
cell of complexity $\Omega(\deg(f)^{2/3})$, and every extension of tribes
on $m$ rows of $m$ bits has a cell of complexity
$\Omega(m^{5/3}/\log^{1/3}m)$, against a known construction with cells of
complexity $O(m^2/\log m)$. Every monotone function on an $m\times n$
array that accepts an array with a full row and rejects one whose rows
are all less than half full has complexity $\Omega((mn)^{2/3})$.
\end{abstract}

\section{Introduction}\label{sec:intro}

For a total Boolean function $f$ let $\R(f)$ be its bounded-error
randomized query complexity, $D(f)$ its deterministic query complexity
and $\deg(f)$ the degree of its multilinear representation over the
reals. Degree is a lower bound for $D(f)$, and restricting to a monomial
of top degree gives a function that every deterministic tree must read
completely. How much randomness can save on such evasive functions is a
basic question about decision trees. Huang's sensitivity theorem
\cite{huang} gives $\R(f)=\Omega(\sqrt{\deg f})$, and Kothari recently
improved the exponent to $0.5148$ \cite[Theorem~3]{kothari}, which also
gives $D(f)=O(\R(f)^{2.943})$. The balanced NAND tree has full degree and
complexity $\Theta(n^{0.7537\ldots})$ \cite{sw,santha}; Saks and
Wigderson conjectured that no Boolean function does better relative to
$D$.

\paragraph{Monotone functions.}
For monotone $f$, sensitivity, block sensitivity and certificate
complexity coincide and $D(f)\le C(f)^2$ \cite{nisan}, so
$\R(f)=\Omega(\sqrt{D(f)})$. For monotone functions with a transitive
symmetry group, O'Donnell, Saks, Schramm and Servedio \cite{osss} bound
the variance of a function by the revealments and influences of a
decision tree. Combined with the bound on total influence for monotone
functions computed by shallow trees, this gives $\R(f)=\Omega(n^{2/3})$
for every nonconstant transitive monotone $f$, and
$\Omega(v^{4/3}/p^{1/3})$ for monotone graph properties on $v$ vertices
with critical probability $p$. For graph properties Sun and Wang
\cite{sunwang} have recently proved $\Omega(v^{3/2})$ by a combinatorial
argument specific to graphs. In all of these arguments symmetry is
essential: it makes all influences equal at the critical bias. Our first
result removes it.

\begin{theorem}[Section~\ref{sec:degree}]\label{thm:degree}
Every monotone total Boolean function $f$ satisfies
$\R(f)=\Omega(\deg(f)^{2/3})$. More generally, if a query to coordinate
$i$ costs $c_i>0$ and the multilinear polynomial of $f$ has a nonzero
monomial on $S$, every bounded-error decision tree has worst-case cost
$\Omega\bigl((\sum_{i\in S}c_i^{3/2})^{2/3}\bigr)$.
\end{theorem}

So the best exponent $\gamma$ with $\R(f)=\Omega(\deg(f)^\gamma)$ for all
monotone $f$ lies between $2/3$ and $0.7537$, compared with
$0.5148\le\gamma\le0.7537$ for general functions. The key step
(Lemma~\ref{gd:balance}) is a product measure under which $f$ has mean
$1/2$ and the covariances $\Cov(f,X_i)$ are proportional to arbitrary
prescribed weights. We find it as a zero of a vector field on the open
cube whose Brouwer degree equals, up to sign, the top coefficient of $f$.
Full degree is exactly what makes the Brouwer degree nonzero. With the
measure in hand, a hybrid argument bounds the covariances from below by
$1/T$ and a martingale argument bounds their weighted sum from above by
$\sqrt T$. A Sylow argument in the style of Rivest and Vuillemin shows
that symmetric monotone functions on a prime power number of bits have
full degree (Proposition~\ref{gd:rv}), so Theorem~\ref{thm:degree}
contains the transitive case on such sizes.

\paragraph{Read-once formulas.}
Read-once threshold formulas have full degree, since the top coefficient
of a composition on disjoint variables is the product of the top
coefficients of the gates, so Theorem~\ref{thm:degree} gives
$\R(f)=\Omega(n^{2/3})$ for all of them. For this class the companion
paper \cite{ro} proves more by a different method: every read-once
threshold formula has $\R(f)\ge n^{0.7537}/3$, which settles the
Saks--Wigderson conjecture there and improves the bound $\Omega(n^{0.51})$
of Heiman and Wigderson \cite{hw}. That proof follows the formula gate by
gate; Theorem~\ref{thm:degree} needs no structure beyond monotonicity.

\paragraph{Homology.}
Degree records only the Euler characteristic of a complex attached to
$f$. For monotone $Q$ on $d$ bits let $\W(Q)$ be the complex of sets $S$
such that $Q$ still accepts when the bits in $S$ are set to zero and all
others to one. Kahn, Saks and Sturtevant \cite{kss} used the topology of
such complexes to prove evasiveness, a deterministic statement. We show
that the dimension of its homology controls randomized complexity.

\begin{theorem}[Section~\ref{sec:homology}]\label{thm:homology}
If $\HH_{s-2}(\W(Q);\mathbb F_2)\ne0$ for some $s\ge2$, then
$R(Q)=\Omega\bigl(d/(s\log 2s)^{1/3}\bigr)$.
\end{theorem}

A disconnected complex forces linear cost, and for tribes on $m$ rows the
complex is a homotopy sphere of dimension $m-2$. The proof looks at the
radius $r(w)$ at which the product measure with log-probabilities
$-r w_i$ makes $Q$ unbiased, as a function of the direction $w$ in the
simplex. It is infinite exactly on $\W(Q)$. At a critical point where
$r$ is large, an entropy bound on pivotal events shows that the Hessian
has many positive directions (Lemma~\ref{hm:index}). Morse theory then
carries the homology class of $\W(Q)$ into a region of product measures
with large average log odds (Lemma~\ref{hm:persistence}), where a second
critical point gives equal covariances and a better trade-off in the
martingale argument.

\paragraph{Applications.}
Since neither theorem needs symmetry, both apply where none is
available. A \emph{monotone grid extension} of $f$ is a monotone Boolean
function on $\prod_i\{0,\ldots,L_i\}$ whose values at the corners
$(L_iy_i)_i$ are $f(y)$; its \emph{cells} are the restrictions to unit
subcubes. Such extensions govern monotone completions of promise problems
that depend only on block weights \cite{grids}. The cells of an extension
need not be symmetric even when $f$ is, but the top coefficient and the
homology of $\W$ both pass to some cell (Section~\ref{sec:apps}). For
tribes $\Tr_{m,k}=\OR_m\circ\AND_k$ this gives a cell of complexity
$\Omega(km^{2/3}/\log^{1/3}m)$ in every extension, where degree gives
only $(mk)^{2/3}$, while the companion paper \cite{grids} constructs
extensions whose cells all cost $O(m+mk/\log m)$. The degree bound also
passes through a difference operator to arbitrary monotone completions
of the half-row promise, giving $\Omega((mn)^{2/3})$ for the question of
\cite{zeronoise,halfrow} (Corollary~\ref{ap:completion}).

\paragraph{Organization.}
Section~\ref{sec:pre} fixes notation. Sections~\ref{sec:balance}
and~\ref{sec:degree} prove Theorem~\ref{thm:degree},
Section~\ref{sec:homology} proves
Theorem~\ref{thm:homology}, and
Section~\ref{sec:apps} gives the applications. Section~\ref{sec:open}
lists open problems and Appendix~\ref{sec:checks} describes the finite
checks that accompany the proofs.

\section{Preliminaries}\label{sec:pre}
We write $R(f)$ for the least worst-case depth of a randomized decision
tree with private coins and error at most $1/3$ on every input (expected
query complexity differs by at most a constant factor, by Markov's
inequality and amplification), and
$\deg f$ for the degree of the unique multilinear real polynomial
representing $f$. Its coefficient on $\prod_{i\in S}x_i$ is
$\sum_{T\subseteq S}(-1)^{|S|-|T|}f(\one_T)$, so full degree on $d$ bits
means $\sum_x(-1)^{d-|x|}f(x)\ne0$. A function is monotone if
$x\le y$ coordinatewise implies $f(x)\le f(y)$. For a product measure
with $\Pr[X_i=1]=p_i$ we write $\Cov(f,X_i)=p_i(1-p_i)\,\partial_iH(p)$,
where $H(p)=\E_pf(X)$ is the multilinear extension; for monotone $f$ this
is the $p$-biased influence of $i$ scaled by $p_i(1-p_i)$.

\section{A balancing product measure}\label{sec:balance}

The probabilistic argument in Section~\ref{sec:degree} has the form of
the influence and revealment bounds of O'Donnell, Saks, Schramm and
Servedio \cite{osss}. There, transitivity at a common bias makes the
coordinate influences equal. Here independent biases and full degree
take the place of a symmetry assumption.
\begin{lemma}[Product measure with prescribed covariance ratios]
\label{gd:balance}
Let $Q:\bits^d\to\bits$ be monotone with $\deg Q=d\ge1$.
Given any $c_1,\ldots,c_d>0$, there are independent
$X_i\sim\operatorname{Bernoulli}(p_i)$ with $0<p_i<1$ and
a number $u>0$ satisfying
\[
       \E Q(X)=1/2,\qquad \Cov(Q(X),X_i)=u c_i
                          \quad(1\le i\le d).
\]
\end{lemma}
\begin{proof}
Write $H(p)=\E_p Q(X)$ for the multilinear extension,
$B_i=p_i(1-p_i)$ and $g_i=B_i\partial_iH=\Cov_p(Q,X_i)$.
Monotonicity gives $\partial_iH\ge0$ on the whole cube.

Use the standard Brouwer degree of a map on the open cube
at zero. We use its invariance when the boundary avoids zero,
the signed Jacobian count for regular values, and existence
of a zero when the degree is nonzero. For this smooth case
one can see all three facts directly. Integrate the pullback
of a smooth volume form of mass one supported sufficiently
near zero. Stokes' theorem gives invariance under the
homotopy since the side boundary misses the support and
the form is closed. At a regular terminal map change of
variables gives the signed count, by the inverse function
theorem and compactness. If the initial map has no zero,
a sufficiently small support gives initial integral zero.

Define
\[
     T(w,r)=\bigl(w_1-w_d,\ldots,w_{d-1}-w_d,H(p)-r\bigr).
\]
Here each $w_i$ is a function of $p$. Homotope $T((g_i/c_i)_i,1/2)$
to $T((B_i)_i,c)$ by linearly interpolating both the vector
and the level, where $0<c<1$ will be chosen shortly.

On a boundary face at least one entry of the interpolated
vector is zero. If the first $d-1$ equations hold, every
entry must vanish. Both $g_i/c_i\ge0$ (by monotonicity) and
$B_i\ge0$, so the two terms of a convex combination cannot
cancel; at positive homotopy time all $B_i$ must vanish,
which forces a vertex, impossible at an interior level. At time zero, take
the smallest face containing $p$. If the restriction is
nonconstant, there is an increasing edge on that face.
Its coordinate has strictly positive partial derivative at
$p$ since the other free coordinates have full support.
Thus all entries can vanish there only for a constant
restriction, also impossible at level $1/2$.

At the terminal map the first equations say $B_i=B_d$.
Away from the center the solutions lie on the disjoint
open segments
\[
    p_v(t)=v+(\mathbf 1-2v)t,\qquad v\in\bits^d,\quad
                                  0<t<1/2 .
\]
Choose $c$ different from the center value and from the
critical values of every nonconstant branch polynomial
$H_v(t)=H(p_v(t))$. A constant branch has value
$H_v(0)=Q(v)\in\{0,1\}$, which $c$ also avoids.
At each root of $H_v(t)=c$, multiply column $i$ of the
Jacobian by $1-2v_i$ for every $i$. For $1\le k\le d-1$, row $k$
becomes $(1-2t)(e_k-e_d)$, and the sum of entries of the last
row is $H_v'(t)$. Consequently the original determinant is
\[
                  (-1)^{|v|}(1-2t)^{d-1} H_v'(t).
\]
The signed number of crossings on a branch is the indicator
that its final value is above $c$, minus the same indicator
at its initial value. The degree is therefore
\[
 \sum_v(-1)^{|v|}
   \left(\ind{H(\mathbf 1/2)>c}-Q(v)\right)
       =-\sum_v(-1)^{|v|}Q(v)\ne0 .
\]
The last sum is, up to sign, the coefficient of the full
monomial. This proves existence at time zero. At an interior
solution every partial derivative $\partial_iH$ is positive, because full
degree makes every coordinate relevant, so the common ratio $u$ is
positive.
\end{proof}

\section{Degree and randomized query complexity}\label{sec:degree}

Allow a query to coordinate $i$ to cost $c_i>0$.
Let $T$ denote a worst-case cost bound.

\begin{theorem}\label{gd:degree}
If $Q$ is monotone and its multilinear polynomial has a
nonzero monomial on $S$, then every
bounded-error tree for $Q$ satisfies
\[
                  T=\Omega\left(
                       \left(\sum_{i\in S}c_i^{3/2}\right)^{2/3}
                            \right).
\]
In particular $R(Q)=\Omega(\deg(Q)^{2/3})$.
\end{theorem}
\begin{proof}
Fix bits outside $S$ to zero. This retains the chosen monomial,
so we may take $S=[d]$ and use Lemma~\ref{gd:balance}. Assume
$d>0$ and cache all probes.

\paragraph{A lower bound on $u$.}
Run the algorithm on $X$, with answer $A$. Let $Y$ be an
independent copy of $X$. In a separate hybrid array initially
equal to $X$, replace each queried coordinate by its $Y$
value immediately after reading it. The algorithm continues
using the original $X$ answers. The final hybrid has the
original product law conditional on the transcript and coins.
The queried entries have been refreshed and unqueried entries
retain their independent laws. In particular its function
value is independent of $A$.

Just before a probe to $i$, conditional on the past and
coins, the hybrid also has the original product law. The
probability that its value under $Q$ changes at this step
is $2B_i\partial_iH=2g_i$. Thus
\[
 \frac16\le
 \Pr[Q(X)\ne Q(\text{final hybrid})]
 \le 2\E\sum_{i\ {\rm queried}}g_i\le 2uT .
\]
For the first inequality, $A$ disagrees with the final
function value with probability $1/2$ and with $Q(X)$ with
probability at most $1/3$.

\paragraph{An upper bound on the sum of covariances.}
Put $Z=\sum_i\sqrt{c_i}(X_i-p_i)$. If $V$ is measurable
from a transcript of cost at most $L$ including its coins,
then
\begin{equation}\label{gd:score}
                 |\E[VZ]|\le\tfrac12\sqrt{L\,\E[V^2]} .
\end{equation}
Indeed conditional expectation replaces $Z$ by the sum over
the distinct queried positions. Its increments in query order
are martingale differences of conditional variance at most
$c_i/4$. The second moment is at most $L/4$, and
Cauchy--Schwarz proves \eqref{gd:score}.

To avoid a logarithmic loss, let $A_j$ be the majority of
the first $2j+1$ independent runs, $j\ge0$. The runs share one
cache of probed coordinates, so their combined transcript
reveals distinct coordinates of total cost at most $(2j+1)T$,
and \eqref{gd:score} applies to it with $L=(2j+1)T$. Then
$\Pr[A_j\ne Q(X)]\le \exp(-(2j+1)/18)$ by Hoeffding's
inequality. Both $A_j$ and $A_{j-1}$ are measurable from
a transcript of cost at most $(2j+1)T$. Consequently for
$j\ge1$ the expectation of $(A_j-A_{j-1})^2$ is at most
$2\exp(-(2j-1)/18)$. Applying \eqref{gd:score} first to
$A_0$ and then to the successive differences gives
\begin{align*}
 u\sum_i c_i^{3/2}
     &=\E[Q(X)Z]\\
     &=\E[A_0 Z]+\sum_{j\ge1}\E[(A_j-A_{j-1})Z]\\
     &\le O(\sqrt T)\left(1+\sum_{j\ge1}
                          \sqrt j\,e^{-j/18}\right)=O(\sqrt T).
\end{align*}
The telescoping limit is valid since $A_j$ converges to
$Q(X)$ in mean square. Combining with $uT\ge1/12$ proves
the theorem.
\end{proof}

\paragraph{How far the exponent can go.}
Restricting to a monomial of top degree makes any function evasive, so
Kothari's bound for evasive functions gives $\R(f)=\Omega(\deg(f)^{0.5148})$
for every Boolean $f$ \cite[Theorem~3]{kothari}. Theorem~\ref{gd:degree}
improves the exponent to $2/3$ for monotone functions. In the other
direction, the balanced binary AND--OR tree of even depth is monotone,
coincides with the NAND tree and has full degree; its randomized
complexity is $\Theta(n^{\beta_0})$ with
$\beta_0=\log_2\frac{1+\sqrt{33}}4\approx0.7537$, by Snir's algorithm and
the lower bounds of Saks and Wigderson \cite{sw} and Santha \cite{santha}.
So the best exponent $\gamma$ with $\R(f)=\Omega(\deg(f)^\gamma)$ for all
monotone $f$ satisfies $2/3\le\gamma\le\beta_0$. Saks and Wigderson
conjectured that $\R(f)=\Omega(D(f)^{\beta_0})$ for every Boolean
function; O'Donnell, Saks, Schramm and Servedio note that this was not
known even for monotone transitive functions \cite{osss}.
Theorem~\ref{gd:degree} gives the exponent $2/3$ for all monotone
functions in the weaker form with $\deg$ in place of $D$.

\paragraph{Symmetry gives full degree.}
The hypothesis of full degree holds automatically in the classical
symmetric setting of Rivest and Vuillemin \cite{rv}.

\begin{proposition}\label{gd:rv}
Let $f$ be monotone and nonconstant on $n=p^k$ bits, $p$ prime, and
invariant under a group $G$ acting transitively on the coordinates. Then
$\deg f=n$.
\end{proposition}
\begin{proof}
Let $P$ be a Sylow $p$-subgroup of $G$ and $G_1$ the stabilizer of a
coordinate. Then $|G|=n|G_1|$, so $|P|=n\,|G_1|_p$, while
$|P\cap G_1|\le|G_1|_p$. The orbit of $P$ through that coordinate
therefore has size at least $n$, and $P$ is transitive. An input fixed by
$P$ is constant on coordinates, so every other $P$-orbit of inputs has
size divisible by $p$. Since $f$ is constant on orbits and
$f(0)=0$, $f(\one)=1$,
\[
  \sum_{x}(-1)^{n-|x|}f(x)\equiv 1\pmod p .
\]
The left side is the coefficient of $x_1\cdots x_n$.
\end{proof}

For such functions Theorem~\ref{gd:degree} gives $\R(f)=\Omega(n^{2/3})$,
which O'Donnell, Saks, Schramm and Servedio proved for all transitive
monotone $f$ \cite{osss}; the point of Theorem~\ref{gd:degree} is that no
symmetry is needed. Proposition~\ref{gd:rv} also says where to look for
examples showing $\gamma=2/3$: a monotone function on $p^k$ bits,
invariant under a transitive group, with worst-case complexity
$n^{2/3+o(1)}$.

\section{Homology and randomized query complexity}\label{sec:homology}
For monotone $Q$ on $d$ bits, define its simplicial complex of zero sets
preserving a win,
\[
      \W(Q)=\{S\subseteq[d]:Q(\one_{[d]\setminus S})=1\}.
\]
This is the losing complex of the order dual of $Q$, and the Alexander
dual of the losing complex of $Q$. We use reduced homology over
$\mathbb F_2$ throughout. Natural logarithms are used in this section.
If $\HH_{s-2}(\W(Q))\ne0$ for some $s\ge2$, then $Q$ is nonconstant
(the complex is neither void nor a full simplex) and depends on every
variable, since a dummy variable is a cone point of $\W(Q)$. So $W$ below
is a proper nonempty subcomplex, and $r$ and $\tau$ are well defined.
\begin{theorem}\label{hm:main}
Let $Q$ be monotone on $d$ bits. If $\HH_{s-2}(\W(Q))\ne0$
for an integer $s\ge2$, then
\[
                 R(Q)=\Omega\left(\frac{d}
                       {(s\log(2s))^{1/3}}\right).
\]
\end{theorem}

The same bound holds for some unit cell of every monotone grid extension
of $Q$ (Corollary~\ref{ap:homology}).

\paragraph{Comparison with degree.}
The top coefficient of $Q$ is, up to sign, the reduced Euler
characteristic of $\W(Q)$. So full degree gives a nonzero class with
some $s\le d$, and Theorem~\ref{hm:main} then gives
$\Omega(d^{2/3}/\log^{1/3}d)$, a logarithm short of
Theorem~\ref{gd:degree}. The point of Theorem~\ref{hm:main} is that a
class in low dimension gives much more: if $\W(Q)$ is disconnected, as
for an OR of two disjoint ANDs, then $R(Q)=\Omega(d)$.

\paragraph{Proof strategy.}
We first work with
logarithms of probabilities. An entropy estimate bounds the
number of positive directions in a Hessian from below. Morse
theory then shows that the class persists inside a specified
region of product measures. Switching to log odds produces
an unbiased output with balanced coordinate covariances and
large average log odds. A decision-tree argument converts the
latter gain into the stronger exponent.

\subsection{A curvature bound from pivotal events}\label{sec:curv}

Let $Y(p)=\E_p Q(X)$ under independent Bernoulli coordinates.
On the probability simplex of directions
$\Delta=\{w\ge0:\sum w_i=1\}$ define
\[
   F(z)=Y((e^{-z_i})_i),\qquad
   r(w)=\sup\{t\ge0:F(tw)\ge 1/2\}.
\]
Write $W=|\W(Q)|\subseteq\Delta$. Then $r=\infty$ exactly
on $W$. Elsewhere $r$ is positive and smooth, with
$F(r(w)w)=1/2$. Indeed the restriction fixing coordinates
outside $\supp w$ to one is nonconstant and monotone, so
some increasing edge has positive probability at every
positive finite time. This gives a strict negative radial
derivative, including in a face. The implicit function
theorem applies locally in the ambient affine space.
For each finite $t$, $\{r\ge t\}=\{w:F(tw)\ge1/2\}$, and
$r$ tends to infinity at $W$.

\begin{lemma}\label{hm:index}
There is a universal $C$ with the following property.
At a critical point of $r$ relative to an open face, if
the Hessian along that face has at most $s-1$ strictly
positive eigenvalues, then $r\le Cs\log(2s)$.
\end{lemma}
\begin{proof}
Only free coordinates $i\in I=\supp w$ occur in the
calculations. The remaining bits are fixed at one.
Write $U=r(w)$, $z_i=Uw_i$, $p_i=e^{-z_i}$ and $q_i=1-p_i$.
At a relative critical point $\nabla F$ on $I$ is a
constant vector, since differentiating $F(rw)=1/2$ along
the face gives zero on its tangent space. Hence
\[
                 p_i\partial_iY=u>0\qquad(i\in I).
\]
The common value is positive by nonconstancy.
The variance bound from revealing independent bits one
at a time gives
\begin{equation}\label{hm:var}
 \tfrac14=\Var Q\le\sum_{i\in I}p_iq_i\partial_iY
           =u\sum_{i\in I}q_i\le uU.
\end{equation}
Indeed the martingale variance contribution is bounded
by $p_iq_i$ times the probability of pivotality, by
conditional Jensen. In particular $p_i\ge u$, so
$z_i\le\log(1/u)\le\log(4U)$.

Write $H=\nabla^2 F(z)$ on $I$. Its diagonal entries
are $u$ by multilinearity. For a tangent vector $v$,
a second differentiation gives
\[
             D^2r(w)[v,v]=\frac{U^2}{u}\,v^\top H v .
\]
Thus $H$ has at most $s$ positive eigenvalues, since the
tangent subspace has codimension one. The same holds for
\[
            M=\diag(\sqrt{z_i})\, (H/u)\,\diag(\sqrt{z_i}),
                    \qquad\tr M=U.
\]

\paragraph{Controlling rows of the Hessian.}
Let $E_i$ be the event that changing $X_i$ changes $Q$.
Its probability is $\partial_iY=u/p_i$. For $j\ne i$ put
$a_{ij}=\Pr(X_j=1\mid E_i)$. Differentiating the probability
of $E_i$ with respect to $p_j$ gives
\[
      \eta_{ij}:=\frac{H_{ij}}u
       =\frac{p_i p_j\partial_{ij}Y}{u}
       =\frac{a_{ij}-p_j}{q_j}.
\]
If $D(a\Vert p)$ is Bernoulli relative entropy, then
\begin{equation}\label{hm:kl}
          \sum_{j\ne i}D(a_{ij}\Vert p_j)
               \le\log(p_i/u)\le \log(4U).
\end{equation}
The relative entropy of the conditional distribution given
$E_i$ against the original product law is $\log(1/\Pr(E_i))$.
Subtracting the sum of marginal relative entropies leaves
the nonnegative divergence from the product of the conditional
marginals.

We use the elementary estimate
\begin{equation}\label{hm:bern}
 D(a\Vert p)\ \ge\ c\,\log(1/p)
          \min\{|\eta|,\eta^2\},\qquad
                    \eta=(a-p)/(1-p)
\end{equation}
with $c=1/8$. (Numerically the best constant is $2\ln2-1$; see
Appendix~\ref{sec:checks}.) To see it, for $p\ge1/2$ put
$b=|a-p|$ and $q=1-p$. The second derivative in $a$ is
$1/[a(1-a)]$, giving $D\ge b^2/(2(q+b))$ by integration.
Use $\log(1/p)\le2q$: if $b\le q$ then $D\ge b^2/(4q)\ge
\log(1/p)\eta^2/8$, and if $b>q$ then $D\ge b/4\ge\log(1/p)|\eta|/8$.
For $p<1/2$ we have $q\ge1/2$, so $b\le|\eta|\le2b$. If
$e^{-4}\le p<1/2$, Pinsker's inequality gives, for every $a$,
$D\ge2b^2\ge\frac12b^2\log(1/p)\ge\frac18\eta^2\log(1/p)$, and
$\eta^2\ge\min\{|\eta|,\eta^2\}$. For $p<e^{-4}$ it suffices to show
$D\ge\frac12 b^2\log(1/p)$ when $a\le\sqrt p$ and
$D\ge\frac14a\log(1/p)$ otherwise. For $a\le\sqrt p$
the second derivative is at least $1/\sqrt p$ between $a$ and $p$, so
$D\ge b^2/(2\sqrt p)\ge\frac12b^2\log(1/p)$ since
$\sqrt p\log(1/p)\le2/e$. For $a>\sqrt p$ use
$(1-a)\log\frac{1-a}{1-p}\ge p-a$, so
$D\ge a\log(a/p)-a\ge a(\frac12\log(1/p)-1)\ge\frac14a\log(1/p)$
since $\log(1/p)\ge4$; and $|\eta|\le2b\le2a$.

\paragraph{Finishing the index bound.}
Split $M=S+L$, putting the diagonal and off-diagonal entries
with $|\eta_{ij}|\le1$ in $S$, and the others in $L$.
Set $\ell=1+\log(4U)$. Equations~\eqref{hm:kl}--\eqref{hm:bern}
give
\[
 \|S\|_F^2\le\sum_i z_i^2+
      \sum_i z_i\sum_{j\ne i:\,|\eta_{ij}|\le1}
                   z_j\eta_{ij}^2=O(U\ell).
\]
Also $\sum_j|L_{ij}|\sqrt{z_j}\le C'\ell\sqrt{z_i}$.
Conjugating by the diagonal matrix of $\sqrt{z_i}$ bounds
the absolute row sums of a matrix similar to $L$.
Since $L$ is symmetric, $\|L\|_{\rm op}=O(\ell)$.
Let $\Pi$ project onto the positive eigenspace of $M$.
Then
\[
 U\le\tr(\Pi M)\le\sqrt{s}\|S\|_F+s\|L\|_{\rm op}
                     \le O(\sqrt{sU\ell}+s\ell).
\]
Consequently $U=O(s(1+\log(4U)))$. Since $U\ge1/(4u)\ge1/4$ by
\eqref{hm:var} and $x/(1+\log(4x))$ is increasing for $x\ge1/4$, this
implies $U=O(s\log(2s))$. This proves the lemma.
\end{proof}

\subsection{Transporting the homology class}\label{sec:transport}

The function $r$ lives on a simplex, and critical points on its faces
would call for stratified Morse theory. We avoid this by lifting to the
sphere through $\pi(v)_i=v_i^2$: the lift folds the boundary of the
simplex into a closed smooth manifold, and relative critical points on
faces become ordinary critical points on $S^{d-1}$.

\begin{lemma}\label{hm:persistence}
For $B=C_0s\log(2s)$ with $C_0$ sufficiently large, the
inclusion
\[
                    W\longrightarrow D_B:=\{w:r(w)\ge B\}
\]
is injective on $\HH_{s-2}$.
\end{lemma}
\begin{proof}
We take $C_0>3C/2$, with $C$ from Lemma~\ref{hm:index}, so that
$2B/3>Cs\log(2s)$ and, by Lemma~\ref{hm:index}, every relative critical
point of $r$ with value at least $2B/3$ has at least $s$ positive Hessian
directions along its face.

\emph{Step 1: a smooth lift.} Let $\pi:S^{d-1}\to\Delta$,
$\pi(v)_i=v_i^2$, with continuous section $j(w)_i=\sqrt{w_i}$, and put
$f=r\circ\pi:S^{d-1}\to(0,\infty]$. The function
$\Phi(t,v)=F(t\pi(v))=Y((e^{-tv_i^2})_i)$ is smooth on
$\mathbb R\times S^{d-1}$, and at a point with $f(v)<\infty$ we showed
$\partial_t\Phi(f(v),v)<0$. By the implicit function theorem $f$ is smooth
on the open set $\{f<\infty\}$. Moreover $\{f\ge t\}=\{\Phi(t,\cdot)\ge1/2\}$
is closed and $\{f>t\}=\{\Phi(t,\cdot)>1/2\}$ is open, because $\Phi$ is
strictly decreasing in $t$ where $f$ is finite and exceeds $1/2$ for all
$t$ on $\pi^{-1}(W)$. So $f$ is continuous as a map to $(0,\infty]$, and
$f=\infty$ exactly on $\pi^{-1}(W)$.

\emph{Step 2: critical points of the lift.} Let $v$ be a critical point
of $f$ with $f(v)<\infty$, and let $I=\supp\pi(v)$ and
$S_I=\{v'\in S^{d-1}:v'_i=0\ (i\notin I)\}$. Near $v$, $\pi$ maps $S_I$
diffeomorphically onto the open face of $\Delta$ with support $I$, so
$\pi(v)$ is a relative critical point of $r$, and by Sylvester's law of
inertia the Hessian of $f|_{S_I}$ at $v$ has as many positive eigenvalues
as the Hessian of $r$ along the face. At a critical point the Hessian of
$f|_{S_I}$ is the restriction of the Hessian of $f$ to the tangent space
of $S_I$. Hence if $f(v)\ge2B/3$, the Hessian of $f$ at $v$ has at least
$s$ positive eigenvalues.

\emph{Step 3: a neighborhood retraction.} Fix $0<\delta<1/d$ and let $N$
be the set of $w\in\Delta$ such that every nonface $T\subseteq[d]$ of
$\W(Q)$ has some $i\in T$ with $w_i<\delta$. It is open and contains $W$.
For $w\in N$ the set $\{i:w_i>\delta\}$ is nonempty and contains no
nonface, so it is a face, since nonfaces are closed upward. Hence
\[
 \varrho(w)=\frac{((w_i-\delta)_+)_i}{\sum_i(w_i-\delta)_+}
\]
maps $N$ continuously into $W$. On $W$, $\varrho$ is homotopic to the
identity by straight lines inside each face. The sets $D_t$ are closed,
decrease in $t$ and have intersection $W$, so by compactness there is
$U_0>4B$ with $D_{U_0/2}\subseteq N$.

\emph{Step 4: a Morse approximation.} Let $\theta:(0,\infty]\to\mathbb R$
be smooth and nondecreasing with $\theta(x)=x$ for $x\le2U_0$ and
$\theta\equiv3U_0$ on $[3U_0,\infty]$. Then $\tilde f=\theta\circ f$ is
smooth on $S^{d-1}$, since it is constant on the open neighborhood
$\{f>3U_0\}$ of $\pi^{-1}(W)$, and it agrees with $f$ where $f\le2U_0$.
For almost every $a\in\mathbb R^d$ the function
$v\mapsto\tilde f(v)-\langle a,v\rangle$ is a Morse function on the
sphere \cite[Chapter~1, \S7]{gp}, so there are Morse functions $g$
arbitrarily close to $\tilde f$ in $C^2$. We claim that if $g$ is close
enough, every critical point of $g$ with value in $[2B/3,3U_0/2]$ has at
least $s$ positive Hessian directions. Otherwise there are Morse $g_k\to
\tilde f$ in $C^2$ with such critical points $v_k$ having fewer than $s$
positive directions. Passing to a subsequence $v_k\to v$, the point $v$
is a critical point of $\tilde f$ with value in $[2B/3,3U_0/2]$. Since
$\theta$ is nondecreasing and the identity on $(0,2U_0]$, we have
$\theta(x)\ge2U_0$ for $x\ge2U_0$, so $f(v)=\tilde f(v)\le3U_0/2$ and $v$
is a critical point of $f$ with value in $[2B/3,3U_0/2]$, and the Hessians of $g_k$ at $v_k$ converge to that of
$f$ at $v$. By Step~2 the limit has at least $s$ positive eigenvalues, and
the number of positive eigenvalues is lower semicontinuous, a
contradiction. Fix such a $g$ with $\sup|g-\tilde f|\le B/12$.

\emph{Step 5: Morse theory.} Choose regular values $b$ of $g$ in
$(3B/4,5B/6)$ and $u_0$ in $(U_0,5U_0/4)$. Then
\[
 \pi^{-1}(D_B)\subseteq\{g\ge b\},\qquad
 \pi^{-1}(W)\subseteq\{g\ge u_0\}\subseteq\pi^{-1}(D_{U_0/2})
                                  \subseteq\pi^{-1}(N).
\]
Indeed $f\ge B$ gives $g\ge B-B/12>b$; on $\pi^{-1}(W)$,
$g\ge3U_0-B/12>u_0$; and $g\ge u_0$ gives $\tilde f\ge U_0-B/12$, so
$f\ge U_0/2$. All critical values of $g$ in $[b,u_0]$ lie in
$[2B/3,3U_0/2]$. Apply the cell-attachment theorems
\cite[Theorems~3.1--3.2 and Remark~3.4]{milnor} to the Morse function
$-g$ on the compact sphere: $\{g\ge b\}$ has the homotopy type of
$\{g\ge u_0\}$ with one cell attached for each critical point with value
in $(b,u_0)$, of dimension equal to the number of positive Hessian
eigenvalues of $g$ there, hence at least $s$. Therefore
$H_k(\{g\ge b\},\{g\ge u_0\})=0$ for $k\le s-1$, and by the exact sequence
of the pair in reduced homology (valid since $\{g\ge u_0\}\supseteq
\pi^{-1}(W)\ne\emptyset$) the inclusion $\{g\ge u_0\}\to\{g\ge b\}$ is injective on
$\HH_{s-2}$.

\emph{Step 6: conclusion.} The composite
$W\xrightarrow{j}\{g\ge u_0\}\xrightarrow{\pi}N\xrightarrow{\varrho}W$ is
$\varrho|_W$, which is homotopic to the identity; so
$j:W\to\{g\ge u_0\}$ is injective on $\HH_{s-2}$, and so is its
composite with the inclusion into $\{g\ge b\}$. Since $\pi\circ j$ is the
identity, $j(D_B)\subseteq\pi^{-1}(D_B)\subseteq\{g\ge b\}$, and this
composite factors as $W\subseteq D_B\xrightarrow{j}\{g\ge b\}$. Hence the
inclusion $W\to D_B$ is injective on $\HH_{s-2}$.
\end{proof}

\subsection{Balanced covariances at a controlled bias}\label{sec:hbias}

Let $\sigma(t)=1/(1+e^{-t})$. For $x$ in the hyperplane
$V=\{x:\sum_i x_i=0\}$ define the unique $\tau(x)$ with
\[
                Y((\sigma(x_i+\tau(x)))_i)=1/2.
\]
It is smooth since the derivative in the diagonal direction
is strictly positive. The following step uses the location
of the surviving class, beyond its nonvanishing.

\begin{lemma}\label{hm:bias}
Under the assumptions of Theorem~\ref{hm:main}, there is a
critical point of $\tau$ of value at least
$c=\log(d/B)-B/d$, with $B$ as in Lemma~\ref{hm:persistence}.
\end{lemma}
\begin{proof}
For $x\in V_c:=\{x:\tau(x)\le c\}$ put
$p_i=\sigma(x_i+c)$, $z_i=-\log p_i$, $U=\sum_i z_i$.
Now $Y(p)\ge1/2$. Since $1-p_i\le z_i$, Jensen gives
\[
 c=-U/d-d^{-1}\sum_i\log(1-p_i)\ge\log(d/U)-U/d.
\]
It follows that $U\ge B$. Thus $x\mapsto z/U$ maps $V_c$
continuously into $D_B$, since $F(U z/U)\ge1/2$.

In the reverse direction map $w\in W$ to $x_i=A(1-dw_i)$
for a large positive $A$. Every coordinate outside $\supp w$
is one with probability $\sigma(A+c)$ under the product
law above. The joint event of all these ones forces a win,
so a union bound gives $Y(p)\ge1/2$ uniformly for large $A$.
Hence $x\in V_c$. The composite $W\to V_c\to D_B$ is
homotopic to inclusion. In fact the image $z/U$ has total
mass at most $d e^{-A-c}/B$ outside $\supp w$, and the same
holds along the segment from $w$ to $z/U$. At any point
$v$ of that segment, the probability of any zero outside
$\supp w$ under biases $e^{-Bv_i}$ is at most $d e^{-A-c}$.
This proves the claim for sufficiently large $A$. By
Lemma~\ref{hm:persistence}, $V_c$ has a nonzero homology class
in dimension $s-2$.

\emph{No critical point escapes to infinity.} At
$p_i=\sigma(x_i+\tau(x))$ put $g_i=p_i(1-p_i)\partial_iY$ and
$G=\sum_ig_i$. Implicit differentiation gives
\[
              \nabla_V\tau=\one/d-g/G,
\]
which already lies in $V$. On the compact set
$\Lambda=\{p\in[0,1]^d:Y(p)=1/2\}$ the function $G$ is continuous and
positive: on the smallest face of the cube containing $p$ the restriction
of $Q$ is monotone and, since $Y(p)=1/2$, nonconstant, so it has an
increasing edge in a free coordinate $i$; as the free coordinates have
$0<p_i<1$, that edge has positive probability and $g_i>0$. Hence $g/G$ is
continuous on $\Lambda$.

Suppose now that $\tau$ has no critical point with value at least $c$. We
claim that there are $\epsilon,\eta>0$ with $|\nabla_V\tau|\ge\epsilon$
on $\{\tau\ge c-\eta\}$. Otherwise take $x_k\in V$ with
$\tau(x_k)\ge c-1/k$ and $\nabla_V\tau(x_k)\to0$, let $p^{(k)}\in\Lambda$
be the corresponding biases, and pass to a subsequence with
$p^{(k)}\to p^*\in\Lambda$. Then
$\nabla_V\tau(x_k)\to\one/d-g(p^*)/G(p^*)$. If some $p^*_i\in\{0,1\}$
then $g_i(p^*)=0$ and the $i$th coordinate of the limit is $1/d\ne0$.
Otherwise the logits $\lambda^{(k)}_i=x_{k,i}+\tau(x_k)$ converge, so
$x_k$, their centering, converges to some $x^*$, and $\tau(x_k)$, their
average, converges to $\tau(x^*)\ge c$. Then $\nabla_V\tau(x^*)=0$, a
critical point with value at least $c$, a contradiction.

On $\Omega=\{\tau>c-\eta\}$ the vector field
$X=-\nabla_V\tau/|\nabla_V\tau|^2$ is smooth with $|X|\le1/\epsilon$, and
along its flow $\tau$ decreases at unit rate. A flow line started at $x$
with $\tau(x)>c$ therefore stays in $\{\tau\ge c\}\subseteq\Omega$ for
times up to $\tau(x)-c$, and having bounded speed it exists for all those
times. Let $\Theta_t$ be the flow and
$\mathcal H(x,\lambda)=\Theta_{\lambda(\tau(x)-c)_+}(x)$ for
$0\le\lambda\le1$. By continuous dependence on initial conditions
$\mathcal H$ is continuous; it fixes $V_c$ pointwise, and
$\mathcal H(\cdot,1)$ maps $V$ into $V_c$. So $V_c$ is a deformation
retract of the contractible space $V$, and $\HH_{s-2}(V_c)=0$,
contradicting the first part of the proof.
\end{proof}

\subsection{From bias to query cost}\label{sec:hcost}

At the critical point, $Y(p)=1/2$ and
$g_i=\Cov(Q(X),X_i)=v$ is independent of $i$. Let a
randomized algorithm use at most $T$ queries, caching repeats.

\paragraph{Resampling.}
Use an independent product copy to refresh each queried bit
of a separate array initially equal to $X$. The algorithm
always sees the original answers. Conditional on the coins
and all past answers, the hybrid before each new probe has
the original product law. The chance the probe changes the
function on the hybrid is $2p_i(1-p_i)\partial_iY=2v$.
The final hybrid is independent of the transcript, so the
algorithm disagrees with its function value with probability
$1/2$. It disagrees with the original function with
probability at most $1/3$. The union bound gives
\begin{equation}\label{hm:refresh}
                            vT\ge1/12 .
\end{equation}
This is the product-measure revealment argument in the
spirit of \cite{osss}.

\paragraph{Standardized query scores.}
Use
\[
               Z=\sum_i\frac{X_i-p_i}{\sqrt{p_i(1-p_i)}}.
\]
If $D$ is measurable from a transcript of at most $L$
queries including coins, then
$|\E[DZ]|\le\sqrt{L\E[D^2]}$.
Conditional expectation replaces $Z$ by its sum over
distinct queried coordinates. The latter has martingale
increments of conditional variance one until stopping.
Cauchy--Schwarz gives the inequality, even for very biased
coordinates.

Let $A_j$ be majority of $2j+1$ independent runs on $X$,
$j\ge0$. Hoeffding gives
$\Pr(A_j\ne Q)\le\exp(-(2j+1)/18)$. Since
$A_j-A_{j-1}$ is known after at most $(2j+1)T$ probes
and has second moment at most $2\exp(-(2j-1)/18)$,
telescoping as in the proof of Theorem~\ref{gd:degree} gives
\[
 \E[QZ]=\E[A_0Z]+\sum_{j\ge1}\E[(A_j-A_{j-1})Z]
             =O(\sqrt T).
\]
The sum converges absolutely and $A_j\to Q$ in mean square.
On the other hand the average log odds equal $\tau(x)$, so
\[
 \E[QZ]=v\sum_i(p_i(1-p_i))^{-1/2}
       \ \ge\ v d\max\{2,e^{\tau(x)/2}\}.
\]
Indeed $(p_i(1-p_i))^{-1/2}\ge\sqrt{p_i/(1-p_i)}$,
and the geometric mean gives the second bound.
For $B\le d$, Lemma~\ref{hm:bias} implies
$e^{\tau(x)/2}\ge e^{-1/2}\sqrt{d/B}$. For $B>d$ use
the bound by $2$. In either case \eqref{hm:refresh} gives
\[
                   T^{3/2}=\Omega(d^{3/2}/\sqrt B).
\]
This proves Theorem~\ref{hm:main}.
\hfill$\square$

\section{Grid extensions and promise completions}\label{sec:apps}

Both theorems apply to objects where no symmetry is available. The first
is a monotone extension of a function from the cube to a grid, which
arises when one completes a promise problem by a monotone total function
that depends only on the weights of blocks \cite{grids}.

\paragraph{Grid extensions.}
For positive integers $L_i$, a \emph{monotone grid extension} of a
monotone $f$ on $m$ bits is a monotone Boolean map $P$ on
$\prod_i\{0,\ldots,L_i\}$ with $P((L_iy_i)_i)=f(y)$ for $y\in\bits^m$.
The \emph{cell} based at $a$, with $0\le a_i<L_i$, is the Boolean function
$P_a(z)=P(a+z)$ on $\bits^m$. Put
\[
  \rho(f)=\min_{L,P}\ \max_a R(P_a).
\]
The unsubdivided cube is admissible, so $\rho(f)\le R(f)$; the companion
paper \cite{grids} shows that $\rho$ can be much smaller.

\begin{corollary}\label{ap:degree}
For every monotone $f$, $\rho(f)=\Omega(\deg(f)^{2/3})$.
\end{corollary}
\begin{proof}
Let $d=\deg(f)>0$ and fix the coordinates outside a degree-$d$
monomial to zero, both in $f$ and in a grid extension. On this face the
signed corner difference
\[
 \sum_{y\in\bits^d}(-1)^{d-|y|}f(y)
 =\sum_{0\le a_i<L_i}\ 
                \sum_{z\in\bits^d}(-1)^{d-|z|}P(a+z)
\]
telescopes in each coordinate. The left side is nonzero, so some cell on
the face has full degree $d$. It is a restriction of a cell of the
original grid, and Theorem~\ref{gd:degree} applies to it.
\end{proof}

The homology class passes to a cell in the same way.

\begin{lemma}\label{hm:subdivide}
For any extension $P$ of $Q$, if $\HH_j(\W(Q))\ne0$
for $j\ge0$, then $\HH_j(\W(P_a))\ne0$ in some cell.
\end{lemma}
\begin{proof}
Split an interval of one coordinate at an intermediate
integer. On the other coordinates let $A\supseteq B\supseteq C$
be the complexes at the top, intermediate and bottom levels.
For the original box the complex is
$A\cup(v*C)$, where $v$ is the split coordinate and $v*C$
denotes a cone. Its augmented homology is the relative
homology of $(A,C)$, by quotienting the augmented chain
complex by the acyclic cone. Here we use augmented chain complexes
$\tilde C_*$, with $\tilde C_{-1}=\mathbb F_2$ for a nonvoid complex
and $\tilde C_*=0$ for the void complex, and relative homology means
the homology of $\tilde C_*(A)/\tilde C_*(C)$. For void $C$ this is
$\HH_*(A)$ in every degree, including $0$, and the sequence
$0\to\tilde C_*(B)/\tilde C_*(C)\to\tilde C_*(A)/\tilde C_*(C)
\to\tilde C_*(A)/\tilde C_*(B)\to0$ is exact in every degree,
including $-1$, whichever of $B,C$ are void. The two new boxes give
$(A,B)$ and $(B,C)$. Exactness for the triple implies
nonvanishing in at least one of them in the same dimension.
Keep such a box and continue to unit lengths.
\end{proof}

\begin{corollary}\label{ap:homology}
If $\HH_{s-2}(\W(Q))\ne0$ for some $s\ge2$, then every monotone grid
extension of $Q$ has a cell of complexity
$\Omega(d/(s\log 2s)^{1/3})$.
\end{corollary}
\begin{proof}
By Lemma~\ref{hm:subdivide} some cell $P_a$ has
$\HH_{s-2}(\W(P_a))\ne0$; apply Theorem~\ref{hm:main} to it.
\end{proof}

\paragraph{Tribes.}
Let $\Tr_{m,k}=\OR_m\circ\AND_k$. Its complexity is $\Theta(mk)$ and its
degree is full, so Corollary~\ref{ap:degree} gives $\rho(\Tr_{m,k})=
\Omega((mk)^{2/3})$. Homology does better.

\begin{corollary}\label{hm:tribes}
For all $m,k\ge1$,
\[
 \rho(\Tr_{m,k})=\Omega\left(
       \max\left\{m,\frac{k m^{2/3}}{(\log(2m))^{1/3}}\right\}
                     \right).
\]
\end{corollary}
\begin{proof}
For tribes, $\W$ consists of the sets missing an entire row.
For $m\ge2$ its realization retracts onto a copy of
$\partial\Delta^{m-1}$ by summing the masses within each
row, then redistributing each row mass uniformly there.
The straight-line homotopy preserves every absent row.
Thus Corollary~\ref{ap:homology} applies with $s=m$ and $d=mk$. To obtain the extra $\Omega(m)$
bound, fix all but one bit per row high. A maximal losing
point in this OR grid has every coordinate below its top
and every single increment wins. The corresponding OR cell
has $R\ge m/3$ by coupling neighboring inputs. The case $m=1$
follows dually from a minimal winning point of an AND grid.
\end{proof}

The companion paper \cite{grids} constructs grid extensions of
$\Tr_{m,k}$ whose cells all cost $O(m+mk/\log(2m))$, so for $m=k$
\[
 \Omega\left(\frac{m^{5/3}}{(\log(2m))^{1/3}}\right)
 \le \rho(\Tr_{m,m})\le O\left(\frac{m^2}{\log(2m)}\right),
\]
while Corollary~\ref{ap:degree} alone gives only $m^{4/3}$. The origin
cell of that construction still has full degree, and its losing complex
collapses onto that of tribes \cite{grids}: the topology survives in a
cell whose cost is far below $\R(\Tr_{m,k})$, and Corollary~\ref{hm:tribes}
measures how far below it can go.

\paragraph{Promise completions.}
Let $b=\lceil n/2\rceil$. The \emph{half-row promise} $g_n$ accepts
$1^n$ and rejects inputs of weight less than $b$. As a promise problem it
is easy: two random samples decide it. For a monotone $f$ on $m$ bits,
call a monotone total $F$ on $m$ blocks of $n$ bits a \emph{completion}
of $f\circ g_n$ if $F(x)=f(y)$ whenever every block $x_i$ is $1^n$
($y_i=1$) or has fewer than $b$ ones ($y_i=0$). For $f=\OR_m$ these are
the monotone functions on an $m\times n$ array that accept every array
with a full row and reject every array whose rows are all less than half
full. This question arose in work on zero-error search and noisy decision
\cite{zeronoise}; see also \cite{halfrow}.

\begin{corollary}\label{ap:completion}
Every completion $F$ of $f\circ g_n$ has $\deg F\ge b\deg f$, and hence
$\R(F)=\Omega((n\deg f)^{2/3})$. In particular every monotone function
on an $m\times n$ array as above has complexity $\Omega((mn)^{2/3})$.
\end{corollary}
\begin{proof}
Let $d=\deg f$ and fix the outer coordinates outside a monomial of
degree $d$, using all-zero blocks. For a function $W$ on one block define
\[
   \Delta W=W(1^n)-\sum_{s=0}^{b-1}\ell_s(n)
                       \E[W(X)\mid |X|=s],
   \qquad
   \ell_s(t)=\prod_{\substack{0\le j<b\\j\ne s}}\frac{t-j}{s-j},
\]
with uniform expectations on the weight layers. A squarefree monomial
of degree $j$ has layer average $\binom{s}{j}/\binom{n}{j}$, a polynomial
in $s$ of degree $j$. For $j<b$ Lagrange interpolation at
$0,\ldots,b-1$ recovers its value $1$ at $s=n$, so $\Delta$ vanishes on
every monomial of degree below $b$. On the other hand
$\Delta^{\otimes d}F$ uses only promised values, and since
$\sum_s\ell_s(n)=1$ it equals the signed corner difference
$\sum_y(-1)^{d-|y|}f(y)\ne0$ of $f$ on the chosen face. Some monomial of
$F$ therefore has at least $b$ variables in each of the $d$ blocks.
\end{proof}

For $f=\OR_m$ the companion paper \cite{grids} gives completions of
complexity $O(mn/\log(2+\min\{m,\log n\}))$, answering negatively the
question whether $\Omega(mn)$ is needed. Completions that depend only on
the numbers of ones in the rows do need $\Omega(mn)$ \cite{grids}.

\section{Open problems}\label{sec:open}

\paragraph{The monotone exponent.}
Let $\gamma$ be the largest exponent with $R(f)=\Omega(\deg(f)^\gamma)$
for all monotone $f$. Theorem~\ref{gd:degree} and the AND--OR tree give
$2/3\le\gamma\le0.7537$. By Proposition~\ref{gd:rv}, a monotone function
on $p^k$ bits that is invariant under a transitive group and has
worst-case complexity $n^{2/3+o(1)}$ would show $\gamma=2/3$. Benjamini,
Schramm and Wilson \cite{bsw} give monotone functions whose expected cost
on uniformly random inputs is $O(n^{2/3}\log n)$, but worst-case cost is
a different matter: an extremal function must also be cheap under every
biased product measure, where the bound of \cite{osss} grows like
$n^{2/3}/p^{1/3}$. We know of no monotone function of full degree with
worst-case complexity below $n^{0.7537}$.

\paragraph{Read-once formulas and gates.}
For read-once threshold formulas the exponent is $0.7537$ \cite{ro}. The
method there reduces the exponent $0.7537$ for all monotone functions of
full degree to a statement about single gates: every monotone gate of full
degree should admit a coupling of inputs with opposite outputs whose two
answer-dependent costs combine like those of a binary AND--OR tree. This
holds for threshold gates and for all monotone gates on at most four bits,
and is open in general.

\paragraph{Deterministic complexity.}
Is $R(f)=\Omega(D(f)^{2/3})$ for every monotone $f$? The proof of
Theorem~\ref{gd:degree} needs a nonzero monomial. For monotone $f$ one
has $\sqrt{D(f)}\le\deg(f)\le D(f)$, since sensitivity is at most degree
for monotone functions and $D(f)\le s(f)^2$ \cite{nisan,bdw}, and we do
not know how far apart the two ends can be. The best bound in terms of
$D$ for monotone functions remains $R(f)=\Omega(\sqrt{D(f)})$.

\paragraph{Homology.}
Can the logarithm in Theorem~\ref{hm:main} be removed, and is the
exponent $1/3$ of $s$ optimal? By Alexander duality a class of $\W(Q)$ in
dimension $s-2$ is a class of the losing complex of $Q$ in codimension
about $s$. For a monotone graph property on $v$ vertices, $d=\binom v2$,
so a class with $s\log s=o(v^{3/2})$ would give a bound above the
$\Omega(v^{3/2})$ of Sun and Wang \cite{sunwang} for that property. We do
not know natural properties with this feature.

\paragraph{Tribes on a grid.}
For square tribes, $\rho(\Tr_{m,m})$ lies between
$m^{5/3}/\log^{1/3}m$ and $m^2/\log m$. Is there a grid extension whose
cells all cost $O(m^{2-\eps})$? Corollary~\ref{hm:tribes} gives
$\eps\le1/3$; the companion paper \cite{grids} shows that such a grid
would need superpolynomially many distinct row supports of minimal
winning points.

\appendix
\section{Finite verification}\label{sec:checks}
Two standard-library Python scripts accompany the paper as ancillary
files. They check finite calculations used in the proofs and do not
establish any asymptotic statement.

\paragraph{\texttt{check-multiscale.py}.}
For Section~\ref{sec:homology} it verifies the off-diagonal identity
$\eta_{ij}=H_{ij}/u$ with rational probabilities for all monotone
functions of three bits at two product measures (168 identities) and
checks 80 symmetric critical points. The script also checks statements
of the companion paper \cite{grids}.

\paragraph{\texttt{check-entropy.py}.}
A numerical check of the Bernoulli inequality~\eqref{hm:bern}. Over $p$
from $10^{-20}$ to $1-10^{-15}$ and the whole range of $a$, the ratio
$D(a\Vert p)/(\log(1/p)\min\{|\eta|,\eta^2\})$ stays above $0.386$; the
infimum appears to be $2\ln2-1$, approached as $p\to1$ with $a=2p-1$.


\begin{thebibliography}{99}\small
\bibitem{bsw} I. Benjamini, O. Schramm and D. B. Wilson.
\href{https://arxiv.org/abs/math/0410282}{Balanced Boolean functions
that can be evaluated so that every input bit is unlikely to be read}.
In STOC 2005, 244--250.
\bibitem{bdw} H. Buhrman and R. de Wolf. Complexity measures and decision
tree complexity: a survey. Theoretical Computer Science 288 (2002),
21--43.
\bibitem{grids} S. Ben Daniel. Monotone Completions of Promise Problems
and Grid Extensions of Tribes. Companion manuscript, 2026.
\bibitem{halfrow} S. Ben Daniel. Randomized Query Complexity of Monotone
DNFs with a Half-Row in Every Term. Companion manuscript, 2026.
\bibitem{zeronoise} S. Ben Daniel. Zero-Error Search versus Noisy
Decision on Monotone Boolean Functions. Companion manuscript, 2026.
\bibitem{ro} S. Ben Daniel. The Saks--Wigderson Exponent for Read-Once
Threshold Formulas. Companion manuscript, 2026.
\bibitem{gp} V. Guillemin and A. Pollack. \emph{Differential Topology}.
Prentice-Hall, 1974.
\bibitem{hw} R. Heiman and A. Wigderson.
\href{https://doi.org/10.1007/BF01212962}{Randomized vs.\ deterministic
decision tree complexity for read-once Boolean functions}. Computational
Complexity 1 (1991), 311--329.
\bibitem{huang} H. Huang.
\href{https://doi.org/10.4007/annals.2019.190.3.6}{Induced subgraphs of
hypercubes and a proof of the Sensitivity Conjecture}. Annals of
Mathematics 190 (2019), 949--955.
\bibitem{kss} J. Kahn, M. Saks and D. Sturtevant.
\href{https://doi.org/10.1007/BF02579140}{A topological approach to
evasiveness}. Combinatorica 4 (1984), 297--306.
\bibitem{kothari} R. Kothari.
\href{https://arxiv.org/abs/2612.04325}{Deterministic vs.\ randomized
query complexity}. arXiv:2612.04325, 2026.
\bibitem{milnor} J. Milnor. \emph{Morse Theory}. Annals of Mathematics
Studies 51, Princeton University Press, 1963.
\bibitem{nisan} N. Nisan. CREW PRAMs and decision trees. SIAM Journal on
Computing 20 (1991), 999--1007.
\bibitem{osss} R. O'Donnell, M. Saks, O. Schramm and R. A. Servedio.
\href{https://arxiv.org/abs/cs/0508071}{Every decision tree has an
influential variable}. In FOCS 2005, 31--39.
\bibitem{rv} R. L. Rivest and J. Vuillemin. On recognizing graph
properties from adjacency matrices. Theoretical Computer Science 3
(1976), 371--384.
\bibitem{sw} M. Saks and A. Wigderson. Probabilistic Boolean decision
trees and the complexity of evaluating game trees. In FOCS 1986, 29--38.
\bibitem{santha} M. Santha. On the Monte Carlo Boolean decision tree
complexity of read-once formulae. Random Structures \& Algorithms 6
(1995), 75--87.
\bibitem{sunwang} X. Sun and C. Wang.
\href{https://arxiv.org/abs/2612.06110}{An $\Omega(n^{3/2})$ randomized
query lower bound for monotone graph properties}. arXiv:2612.06110, 2026.
\end{thebibliography}
\end{document}